\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Kalai's 3\textasciicircum d conjecture for Hansen polytopes},
 pdfauthor={Mack Grenfell},
 pdfsubject={Face numbers of twisted prisms over independence systems},
 linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\EE}{\mathbb E}

\newcommand{\ind}{\mathbf 1}
\newcommand{\K}{\mathcal K}
\newcommand{\sA}{\mathsf A}
\newcommand{\sF}{\mathsf F}
\newcommand{\sB}{\mathsf B}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\dto}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.4ex plus -.4ex minus -.2ex}{1.1ex plus .2ex}{\normalfont\large\bfseries\color{charcoal}}}
\makeatother
\newcommand{\para}[1]{\medskip\noindent\textbf{#1}}
\begin{document}
\thispagestyle{first}
\begingroup\raggedright
{\fontsize{23}{27}\selectfont\bfseries Kalai's $3^d$ conjecture for\\Hansen polytopes\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 28 December 2026}\par}
\endgroup\vspace{11pt}
\noindent
\begingroup\small\textbf{Abstract.}
The Hansen polytope of an independence system $\K$ on $n$ elements is the convex hull of the
points $\pm(1,\ind_I)$, $I\in\K$. We prove that it has at least $3^{n+1}$ nonempty faces, as
Kalai conjectured for all centrally symmetric polytopes of dimension $n+1$, and that equality
holds exactly when $\K$ consists of the stable sets of a threshold graph. The number of faces
beyond $3^{n+1}$ is at least $16$ for each induced path on four vertices, plus $24$ for each induced
four-cycle or induced pair of disjoint edges, plus $4(2^r-r-2)$ for each minimal nonface of size
$r$. For $n\ge4$ the smallest positive excess is $16$, and we determine when it occurs. The bound
was known for split graphs, by work of Freij, Henze, Schmitt and Ziegler. We write the number of
faces as a sum over all restrictions of $\K$ and bound every term. For graphs this ends with a finite
check on $99$ graphs with at most eight vertices, done in integer arithmetic by two separate
programs.\par\endgroup

\section{Introduction}\label{sec:intro}
Kalai \cite{kalai} conjectured in 1989 that a centrally symmetric polytope of dimension $d$ has at
least $3^d$ nonempty faces, the polytope itself included. The cube has exactly $3^d$. We prove the
conjecture for a class of polytopes that Hansen \cite{hansen} attached to independence systems.

An \emph{independence system} on a finite set $V$ is a family $\K\subseteq2^V$ that contains the
empty set and every singleton and is closed under taking subsets. In other words, $\K$ is a
simplicial complex with vertex set $V$. Its members are the \emph{feasible} sets. Let $n=|V|$ and write
\[
 Q(\K)=\conv\{\ind_I:I\in\K\}\subset\mathbb R^V,\qquad
 H(\K)=\conv\{\pm(1,\ind_I):I\in\K\}\subset\mathbb R\times\mathbb R^V,
\]
where $\ind_I$ is the incidence vector of $I$. The \emph{Hansen polytope} $H(\K)$ is the twisted
prism over $Q(\K)$. It is centrally symmetric, and it has dimension $n+1$ because $\K$ contains the
singletons. Let $N(\K)$ be its number of nonempty faces, $H(\K)$ included.

The stable sets of a graph $G$ form an independence system, and we write $H(G)$ and $N(G)$ in this
case. A graph is \emph{threshold} if it can be built from the empty graph by adding vertices one at
a time, each adjacent to all or to none of the earlier ones.

\begin{theorem}\label{thm:main}
Every independence system $\K$ on $n$ elements satisfies $N(\K)\ge3^{n+1}$. Equality holds if and
only if $\K$ consists of the stable sets of a threshold graph.
\end{theorem}

The second theorem describes the excess over $3^{n+1}$. For $W\subseteq V$ let
$\K[W]=\{I\in\K:I\subseteq W\}$. Let $p(\K)$ be the number of four-element sets $W$ for which
$\K[W]$ consists of the stable sets of a path, and $r(\K)$ the number for which it consists of the
stable sets of a four-cycle or of two disjoint edges. A \emph{minimal nonface} is an inclusion-minimal
subset of $V$ that is not in $\K$.

\begin{theorem}\label{thm:gap}
For every independence system $\K$ on $n$ elements,
\begin{equation}\label{eq:gap}
 N(\K)\ \ge\ 3^{n+1}+16\,p(\K)+24\,r(\K)+4\sum_R\bigl(2^{|R|}-|R|-2\bigr),
\end{equation}
where the sum is over the minimal nonfaces $R$. If $n\ge4$ and $N(\K)>3^{n+1}$, then
$N(\K)\ge3^{n+1}+16$. Equality holds here if and only if $\K$ consists of the stable sets of a graph
that is formed by a path on four vertices and a threshold graph, possibly empty, in which
every vertex of the threshold graph is adjacent to the two middle vertices of the path and to neither end.
\end{theorem}

Minimal nonfaces of size two contribute nothing to the sum, and one of size three contributes $12$. For
$n=3$ the only system that does not come from a threshold graph is the boundary of a triangle, and
its Hansen polytope has $81+12$ nonempty faces.

\para{What was known.} The conjecture holds in dimensions at most four \cite{swz}, and a recent
preprint proves it in dimension five \cite{dl}. It is known for simple and simplicial polytopes
\cite{stanley}, for polytopes that are symmetric under reflection in every coordinate hyperplane
\cite{cp,sw}, and for the larger class of locally anti-blocking polytopes \cite{sw}. Sanyal, Werner and
Ziegler \cite{swz} used Hansen polytopes to disprove two stronger conjectures of Kalai. Freij, Henze,
Schmitt and Ziegler \cite{fhsz} then proved Theorem~\ref{thm:main} for split graphs, with an
exact formula for $N(G)$ \cite[Theorem~15, Corollary~17]{fhsz}. They also found the
graphs in Theorem~\ref{thm:gap} and showed that they have excess $16$
\cite[Proposition~18, Corollary~19]{fhsz}. We know of no earlier proof of the bound for all
graphs, or for all perfect graphs. Section~\ref{sec:remarks} shows that Hansen polytopes of split graphs are
symmetric under all coordinate reflections in suitable coordinates, so that the split case also
follows from \cite{cp,sw}. The Hansen polytope of two disjoint edges is not even locally anti-blocking
in any coordinates, so the general case does not follow in this way.

\para{Outline.} Section~\ref{sec:words} writes $N(\K)+1$ as a sum over the subsets $U\subseteq V$ of
numbers $c(U)$ that depend only on $\K[U]$. Each $c(U)$ counts pairs of faces of $Q(\K[U])$ that
satisfy a condition at every element of $U$. We have $c(\varnothing)=4$, and
Theorem~\ref{thm:main} follows from
\begin{equation}\label{eq:goal}
 c(U)\ge3\cdot2^{|U|}\qquad(U\ne\varnothing).
\end{equation}
Sections~\ref{sec:dual} and~\ref{sec:local} give the tools: a duality, an inequality for deleting an element, and
a finite test that proves \eqref{eq:goal} for all systems with a given restriction.
Sections~\ref{sec:split}--\ref{sec:graphs} prove \eqref{eq:goal} for graphs. We count exactly when the
graph is split or becomes split after deleting a vertex. Every other graph contains one of $99$ small graphs
to which the finite test applies. Sections~\ref{sec:rank}--\ref{sec:balance} treat
systems with a minimal nonface of size at least three. Section~\ref{sec:gap} proves the statements
about equality and excess, and Section~\ref{sec:check} describes the finite checks.

\section{Counting faces with words}\label{sec:words}
Sections~\ref{sec:words}, \ref{sec:dual} and~\ref{sec:rank} apply to any full-dimensional polytope
$Q\subset\mathbb R^V_{\ge0}$ that is \emph{down-closed}, which means that $0\le y\le x\in Q$ implies $y\in Q$.
The polytope $Q(\K)$ has this property. If $x=\sum_I\lambda_I\ind_I$ and $0\le y\le x$, choose $I$
with probability $\lambda_I$ and keep each $i\in I$ independently with probability $y_i/x_i$. The
result is a random feasible set with mean $y$.

For $S\subseteq V$ let $Q[S]$ be the set of points of $Q$ that vanish outside $S$, as a polytope in
$\mathbb R^S$. Since $Q$ is down-closed, $Q[S]$ is also the projection $\{x_S:x\in Q\}$, and
$Q(\K)[S]=Q(\K[S])$.

A \emph{core} on $S$ is a face $X$ of $Q[S]$ such that $X$ is the set of maximizers of a linear form
whose coefficients are all positive, and every $i\in S$ has a point $x\in X$ with $x_i>0$. The only
core on $\varnothing$ is the point $0$. Let $X$ be a core on $S$. An element $i\notin S$ is
\emph{free} for $X$ if some $x\in Q[S\cup\{i\}]$ has $x_S\in X$ and $x_i>0$. Otherwise it is
\emph{blocked}. The \emph{word} of $X$ has a letter at each element of $V$: $\sA$ (active) on $S$,
$\sF$ at the free elements and $\sB$ at the blocked ones. We count words with multiplicity, one for each core. The core on
$\varnothing$ has the word $\sF\sF\cdots\sF$. We add one \emph{extra word} $\sB\sB\cdots\sB$, which
belongs to no core, and call the other words \emph{real}. If $V=\varnothing$ there are two words, both empty.

The words of $Q$ that are inactive at $i$ correspond, after deletion of the letter at $i$, to the
words of $Q[V\setminus\{i\}]$. This holds because cores on $S$, and the letters at elements other than $i$,
do not involve $i$ when $i\notin S$.

Two words are \emph{compatible} if they differ at every element of $V$. Let $c(V)$ be the number of
ordered pairs of compatible words, and let $c(U)$ be the same number for $Q[U]$. Thus $c(\varnothing)=4$.

\begin{proposition}\label{prop:sum}
Let $Q$ be a full-dimensional down-closed polytope in $\mathbb R^V_{\ge0}$. The number $N$ of nonempty faces
of $H=\conv\bigl((1,Q)\cup(-1,-Q)\bigr)$ satisfies
\begin{equation}\label{eq:sum}
 N+1=\sum_{U\subseteq V}c(U).
\end{equation}
\end{proposition}
\begin{proof}
\emph{Faces of $Q$.} Let $Y$ be a nonempty face of $Q$, the set of maximizers of a form $\ell$. If
$i$ is positive somewhere on $Y$, then $\ell_i\ge0$, because $x_i$ can be decreased within $Q$. Let
$S$ be the set of these $i$ with $\ell_i>0$, and $T$ the set of those with $\ell_i=0$. If $x\in Y$ then
$\ell(x_S)=\ell(x)$, so $x_S\in Y$. Hence $X=\{x_S:x\in Y\}$ is the set of maximizers of $\ell$ on $Q[S]$. It is
a core on $S$, the elements of $T$ are free for $X$, and
\[
 Y=Y(X,T):=\{x\in Q:\ x_S\in X,\ x_i=0\text{ for }i\notin S\cup T\}.
\]
Conversely, let $X$ be a core on $S$, given by a positive form on $\mathbb R^S$, and let $T$ be any set of free elements for
$X$. Extend the form by $0$ on $T$ and by $-1$ on the rest. The maximizers are the points of $Y(X,T)$. Every
element of $T$ is positive somewhere on this face. We recover $S$ from the face as the set of those $i$
for which replacing $x_i$ by $0$ takes some point $x$ out of it, and then $X$ and $T$. So
the nonempty faces of $Q$ correspond to the pairs $(X,T)$, and a core with $f$ free elements accounts for
$2^f$ faces.

\emph{Faces of $H$ that meet both copies of $Q$.} Such a face is the set of maximizers of a form
$(c,\ell)$ on $\mathbb R\times\mathbb R^V$ with $c+\max_Q\ell=-c+\max_Q(-\ell)$. Every $\ell$ occurs with exactly one $c$, and the face is
determined by the faces $Y_+=Y(X_+,T_+)$ and $Y_-=Y(X_-,T_-)$ of $Q$ where $\ell$ and $-\ell$ are
maximal. Let $X_\pm$ be a core on $S_\pm$. Since $\ell>0$ on $S_+$ and $\ell<0$ on $S_-$, these sets
are disjoint, no element of $S_+$ lies in $T_-$, and no element of $S_-$ lies in $T_+$. Let
$i\notin S_+\cup S_-$. If $i$ is free for $X_+$ then $\ell_i\le0$, since otherwise a point $x$ with
$x_{S_+}\in X_+$ and $x_i>0$ would exceed the maximum. If $i$ is free for $X_-$ then $\ell_i\ge0$. So an
element that is free for both lies in $T_+$ and in $T_-$. An element that is blocked for both
lies in neither. An element that is free for exactly one of the two cores may or may not lie in the
corresponding set $T_\pm$.

All these choices occur. Let $X_\pm$ be cores on disjoint sets $S_\pm$, exposed by positive forms
$\ell_\pm$, and let $Z$ be a set of elements outside $S_+\cup S_-$ each of which is free for exactly one of the
cores. Let $\ell^0$ be $\ell_+$ on $S_+$, $-\ell_-$ on $S_-$ and $0$ elsewhere. Let $\ell^1_i$ be $-1$ if
$i\in Z$ is free for $X_+$, $+1$ if $i\in Z$ is free for $X_-$, and $0$ otherwise. For small
$\varepsilon>0$ the maximizers of $\ell^0+\varepsilon\ell^1$ are the maximizers of $\ell^0$ at which
$\ell^1$ is largest. The maximizers of $\ell^0$ are the $x\in Q$ with $x_{S_+}\in X_+$ and
$x_{S_-}=0$. They vanish at the elements that are blocked for $X_+$. On them $\ell^1$ is minus the sum of the $x_i$
with $i\in Z$ free for $X_+$, and its largest value is $0$. So the free elements of $X_+$ in $Z$ are
excluded from $T_+$ and no others are. The same argument for $-\ell^0-\varepsilon\ell^1$ applies to $X_-$.

\emph{The sum.} By the last two paragraphs a pair of real words accounts for $\prod_iM(w_i,w_i')$
faces that meet both copies, where
\[
 M=\begin{pmatrix}0&1&1\\1&1&2\\1&2&1\end{pmatrix}\quad\text{with rows and columns in the order }\sA,\sF,\sB.
\]
A core with $f$ free elements accounts for $2^f=\prod_iM(w_i,\sB)$ faces in $(1,Q)$, and for as many in $(-1,-Q)$. These are
the products for the pairs formed with the extra word, in the two orders. The extra word paired with itself gives $1$. Therefore
$N+1=\sum_{(w,w')}\prod_iM(w_i,w'_i)$, over all ordered pairs of words. Write $M(a,b)=\ind[a\ne b]+\ind[a\ne\sA\ne b]$ and expand the
product. The term in which the first summand is taken exactly on $U$ counts the pairs of words that
are inactive outside $U$ and differ on $U$, which are the pairs counted by $c(U)$.
\end{proof}

Since $4+\sum_{U\ne\varnothing}3\cdot2^{|U|}=3^{n+1}+1$, the bound $N\ge3^{n+1}$ follows
from \eqref{eq:goal}. From now on the aim is to prove $c(V)\ge3\cdot2^n$ for every independence system on a nonempty set $V$.

We call a point $x\in Q$ \emph{maximal} if no other point $y\in Q$ satisfies $y\ge x$.

\begin{lemma}\label{lem:cover}
All points of a core on $S$ are maximal in $Q[S]$, and every maximal vertex of $Q[S]$ lies in a core on
$S$. In particular every $S\subseteq V$ has a core.
\end{lemma}
\begin{proof}
The first statement holds because the form is positive. Let $x$ be a maximal vertex of $Q[S]$. The
closed cone of feasible directions at $x$ meets the nonnegative orthant only in $0$, so it can be separated from the
simplex $\{z\ge0:\sum z_i=1\}$ by a form with positive coefficients that is maximal at $x$ on $Q[S]$. Suppose some
$i\in S$ vanishes on the face of all maximizers. Increase the coefficient of $i$ until, for the first time, a
vertex with positive $i$-th coordinate also attains the maximum. The old maximizers remain maximizers, and one more
element of $S$ is positive somewhere on the face. After finitely many steps the face is a core.
\end{proof}

For $Q(\K)$ the maximal vertices of $Q[S]$ are the vectors $\ind_I$ where $I$ is a maximal feasible subset of
$S$, because a point $y\ge\ind_I$ of $Q[S]$ is a convex combination of vectors $\ind_J$ with $I\subseteq J\in\K[S]$. A core on $S$ is therefore the convex hull of $\ind_I$ for a family of maximal feasible subsets of $S$, and we also
call this family the core. Its union is $S$. An element $i\notin S$ is free for the core if and only if
$I\cup\{i\}$ is feasible for some $I$ in the family. To see this, write a point $x$ with $x_S\in X$ and $x_i>0$ as a convex
combination of vectors $\ind_J$, $J\in\K[S\cup\{i\}]$. Some $J$ contains $i$, and all the sets $J\setminus\{i\}$ belong to the family.

\section{Duality and deletion}\label{sec:dual}
The antiblocker of $Q$ is $Q^*=\{y\in\mathbb R^V_{\ge0}:x\cdot y\le1\text{ for all }x\in Q\}$, see \cite{fulkerson}. It is again
full-dimensional and down-closed, $Q^{**}=Q$, and $Q[S]^*=Q^*[S]$.

\begin{lemma}\label{lem:dual}
Exchanging the letters $\sF$ and $\sB$ turns the words of $Q$ into the words of $Q^*$.
\end{lemma}
\begin{proof}
The real word $\sF\cdots\sF$ of the empty support and the extra word are exchanged. Let $X$ be a core on $S\ne\varnothing$, given by a positive form
$y_0$ with maximum $1$ on $Q[S]$. Put
\[
 X^*=\{y\in Q^*[S]:x\cdot y=1\text{ for all }x\in X\}.
\]
Then $y_0\in X^*$. If $x_0$ is a relative interior point of $X$, then $x_0>0$ on $S$, and $X^*$ is the set
of maximizers of $x_0$ on $Q^*[S]$. So $X^*$ is a core of $Q^*$ on $S$. Moreover $X^{**}\subseteq\{x\in Q[S]:x\cdot y_0=1\}=X$, so $X^{**}=X$ and $X\mapsto X^*$ is a
bijection.

Let $i\notin S$. If $i$ is free for both $X$ and $X^*$, there are $x\in Q[S\cup\{i\}]$ and $y\in Q^*[S\cup\{i\}]$ with $x_i,y_i>0$,
$x_S\in X$ and $y_S\in X^*$. Then $x\cdot y=1+x_iy_i>1$, which is impossible. If $i$ is blocked for $X$, every vertex $x$ of
$Q[S\cup\{i\}]$ with $x_i>0$ has $x_S\cdot y_0<1$. Hence $(y_0,\varepsilon)\in Q^*[S\cup\{i\}]$ for small
$\varepsilon>0$, and $i$ is free for $X^*$.
\end{proof}

\begin{lemma}\label{lem:roof}
Let $i\in V$. For each $j\ne i$ choose one of the sets $\{\sF,\sB\}$, $\{\sA,\sF\}$, $\{\sA,\sB\}$. Among the words whose letter at
$j$ lies in the chosen set for every $j\ne i$, let $n_{\sA},n_{\sF},n_{\sB}$ be the numbers of those with
letter $\sA,\sF,\sB$ at $i$. Then $n_{\sA}\ge n_{\sF}$ and $n_{\sA}\ge n_{\sB}$.
\end{lemma}
\begin{proof}
We may delete the elements $j$ with the set $\{\sF,\sB\}$. Let $T$ and $U$ be the sets of elements with
$\{\sA,\sF\}$ and with $\{\sA,\sB\}$, so that now $V=T\cup U\cup\{i\}$.

\emph{Claim.} Let $V=T\cup U\cup R$ be a partition. The real words with letters in $\{\sA,\sF\}$ on $T$, in $\{\sA,\sB\}$ on $U$ and
equal to $\sA$ on $R$ correspond to the nonempty faces $Y$ of $Q$ such that every element of $T\cup R$ is
positive somewhere on $Y$, and $Y$ is the set of maximizers of a form with nonnegative coefficients that is positive on $U\cup R$.
For such a word, with core $X$ on $S$, take $Y=Y(X,T\setminus S)$. The free elements of $X$ are those of $T\setminus S$, so $Y$ is the set of maximizers of
the form that exposes $X$, extended by $0$. The points of $Y$ vanish on $U\setminus S$, so we may add small positive coefficients
there without changing the maximizers. Conversely, let $Y$ be given with a form $\ell$, and let $Y=Y(X,T')$ as in the proof of
Proposition~\ref{prop:sum}. Then $R\subseteq S$ and $T'\subseteq T$. An element of $T\setminus S$ is
positive somewhere on $Y$, so it is in $T'$ and is free. An element $j\in U\setminus S$ has $\ell_j>0$, so it
is not free. Thus $T'=T\setminus S$ and the two maps are inverse to each other.

Now we compare $n_{\sF}$ and $n_{\sA}$. A word counted by $n_{\sF}$ is real. By the claim for $Q_0=Q[V\setminus\{i\}]$ and $R=\varnothing$ it gives
a face $Y$ of $Q_0$ with a form $u\ge0$ that is positive on $U$. For $x\in Q_0$ let $g(x)$ be the largest $s$ with
$(x,s)\in Q$, where the last coordinate is that of $i$. The function $g$ is concave and nonnegative. It is positive somewhere on $Y$ because $i$ is free, so it is positive at
some relative interior point $x$ of $Y$. A facet of $Q$ that does not lie in a coordinate hyperplane contains a point with positive coordinates only.
Each coordinate can be decreased there, so the outer normal vector is nonnegative.
Hence $g$ is the minimum of finitely many functions $b-v\cdot z$ with $v\ge0$. Choose
one of them with $g(x)=b-v\cdot x$. For $(z,s)\in Q$ we have $u\cdot z\le u\cdot x$ and $s\le b-v\cdot z$, so
\[
 (u+v)\cdot z+s\ \le\ u\cdot x+b ,
\]
and equality holds at $(x,g(x))$. The set $Y'$ of points with equality is a face of $Q$. It projects into $Y$, since
equality forces $u\cdot z=u\cdot x$, and it contains $(x,g(x))$, at which every element of $T\cup\{i\}$ is positive. Its form $(u+v,1)$ is
nonnegative and is positive on $U\cup\{i\}$. By the claim with $R=\{i\}$ it gives a word counted by $n_{\sA}$. The face $Y$ is the smallest face of $Q_0$
that contains the projection of $Y'$, so different words give different words. This proves $n_{\sA}\ge n_{\sF}$. By Lemma~\ref{lem:dual} the same argument for $Q^*$ gives $n_{\sA}\ge n_{\sB}$.
\end{proof}

We use the lemma in the following form. If the letter at $i$ must lie in $\{\sA,\sF\}$ or in $\{\sA,\sB\}$ and we delete $i$, the number of
words that pass the conditions does not increase. Before the deletion it is $n_{\sA}+n_{\sF}$ or $n_{\sA}+n_{\sB}$, and afterwards it is
$n_{\sF}+n_{\sB}$.

\begin{corollary}\label{cor:step}
For every $i\in V$ we have $c(V)\ge\frac32\,c(V\setminus\{i\})$.
\end{corollary}
\begin{proof}
Let $u_{ab}$ be the number of ordered pairs of words that differ at every $j\ne i$ and have letters $a$ and $b$ at $i$. If the second word is
fixed, the conditions on the first word are of the kind in Lemma~\ref{lem:roof}. So $u_{\sA\sF}\ge\max(u_{\sF\sF},u_{\sB\sF})$ and $u_{\sA\sB}\ge\max(u_{\sF\sB},u_{\sB\sB})$. Since $u_{ab}=u_{ba}$,
\[
 c(V)=2(u_{\sA\sF}+u_{\sA\sB}+u_{\sF\sB})
 \ge2\Bigl(\frac{3u_{\sF\sF}+u_{\sF\sB}}4+\frac{u_{\sF\sB}+3u_{\sB\sB}}4+u_{\sF\sB}\Bigr)
 =\frac32\bigl(u_{\sF\sF}+2u_{\sF\sB}+u_{\sB\sB}\bigr),
\]
and the last sum is $c(V\setminus\{i\})$.
\end{proof}

For $S\subseteq V$ let $q(S)$ be the number of cores on $S$, and let $b(S)$ be the number of ordered pairs of compatible words
whose first word is real with active set $S$. For $k\subseteq t\subseteq V$ let $m(t,k)$ be the number of
words of $Q[t]$ with letters in $\{\sA,\sB\}$ on $k$ and in $\{\sA,\sF\}$ on $t\setminus k$.

\begin{lemma}\label{lem:partner}
Let $w$ be a real word with active set $S$. Let $t\subseteq V\setminus S$ and let $k$ be the set of
free elements of $w$ in $t$. Then $w$ has at least $m(t,k)$ compatible words. In particular $b(S)\ge2q(S)\ge2$.
\end{lemma}
\begin{proof}
A word compatible with $w$ is inactive on $S$. At the other elements its letter must lie in $\{\sA,\sB\}$ where $w$ is free, and in $\{\sA,\sF\}$ where $w$ is blocked. Delete $S$, and then all elements outside
$t$ with Lemma~\ref{lem:roof}. This leaves $m(t,k)$ words. For $t=\varnothing$ there are two words, both empty.
\end{proof}

We also note, for later use, that the extra word is compatible with exactly $m(V,\varnothing)$ words, so
\begin{equation}\label{eq:extra}
 c(V)=\sum_{S\subseteq V}b(S)+m(V,\varnothing).
\end{equation}

\section{A local test}\label{sec:local}
From now on $Q=Q(\K)$. We call the minimal nonfaces of size two \emph{edges} and those of size at least three \emph{large}. The edges form a
graph on $V$. Two elements that do not form an edge are \emph{nonadjacent}, and such a pair is feasible.

Fix $W\subseteq V$ and $B\subseteq V\setminus W$. For $t\subseteq W$ let $S_t=B\cup(W\setminus t)$. We look for a lower bound for $\sum_{t\subseteq W}b(S_t)$.
Let $k(t)$ be the set of those $j\in t$ for which some maximal feasible subset $I$ of $S_t$ has $I\cup\{j\}\in\K$. The free
elements in $t$ of every core on $S_t$ belong to $k(t)$. If $q(S_t)=1$ they are exactly the elements of $k(t)$, because
by Lemma~\ref{lem:cover} the only core contains all maximal feasible subsets of $S_t$. Let $m_0(t,k)$ be numbers with
$0\le m_0(t,k)\le m(t,k)$. Lemma~\ref{lem:partner} gives
\begin{equation}\label{eq:cost}
 b(S_t)\ge c_0(t,k(t)),\qquad
 c_0(t,k)=\min\Bigl(m_0(t,k),\,2\min_{h\subseteq k}m_0(t,h)\Bigr),
\end{equation}
where the second alternative covers the case $q(S_t)\ge2$.

The sets $k(t)$ are not arbitrary. Let $i,j\in t$ be distinct elements that do not lie in a common large minimal nonface of $\K$. Then
\begin{equation}\label{eq:monotone}
 \begin{aligned}
 &\text{if $ij$ is an edge and }j\in k(t\setminus\{i\}),\text{ then }j\in k(t);\\
 &\text{if $ij$ is not an edge and }j\in k(t),\text{ then }j\in k(t\setminus\{i\}).
 \end{aligned}
\end{equation}
Note that $S_{t\setminus\{i\}}=S_t\cup\{i\}$. In the first case let $I$ be a maximal feasible subset of $S_t\cup\{i\}$ with $I\cup\{j\}\in\K$. Then $i\notin I$, so $I$ is also a
maximal feasible subset of $S_t$. In the second case let $I$ be a maximal feasible subset of $S_t$ with $I\cup\{j\}\in\K$. If $I\cup\{i\}$ is
infeasible, $I$ is maximal in $S_t\cup\{i\}$. If $I\cup\{i\}$ is feasible, it is maximal there, and $I\cup\{i,j\}$ is feasible, since a minimal nonface contained in it
would contain both $i$ and $j$.

\begin{proposition}[Local test]\label{prop:local}
Let $D$ be a positive integer. Start with the table $L(t,k)=D\,c_0(t,k)$, $k\subseteq t\subseteq W$. For each triple $(t,i,j)$ as in
\eqref{eq:monotone} choose an integer $w\ge0$, and let $\epsilon=1$ if $ij$ is an edge and $\epsilon=-1$ if not. Add $\epsilon w$ to $L(t\setminus\{i\},k)$ for all
$k\subseteq t\setminus\{i\}$ that contain $j$, and subtract $\epsilon w$ from $L(t,k)$ for all $k\subseteq t$
that contain $j$. For the resulting table,
\begin{equation}\label{eq:min}
 \sum_{t\subseteq W}b(S_t)\ \ge\ \frac1D\sum_{t\subseteq W}\,\min_{k\subseteq t}L(t,k).
\end{equation}
\end{proposition}
\begin{proof}
By \eqref{eq:monotone} each step changes $\sum_tL(t,k(t))$ by $\epsilon w\bigl(\ind[j\in k(t\setminus\{i\})]-\ind[j\in k(t)]\bigr)\le0$. So
$D\sum_tb(S_t)\ge D\sum_tc_0(t,k(t))\ge\sum_tL(t,k(t))$ for the final table.
\end{proof}

The right side of \eqref{eq:min} depends only on $\K[W]$, on the choice of the multipliers $w$, and on which pairs in $W$ may be used. If it is at least
$3\cdot2^{|W|}$, then summing over $B\subseteq V\setminus W$ gives $\sum_Sb(S)\ge3\cdot2^n$, and $c(V)\ge3\cdot2^n$ by \eqref{eq:extra}.

\section{Split graphs}\label{sec:split}
In Sections~\ref{sec:split}--\ref{sec:graphs}, $\K$ consists of the stable sets of a graph $G$ on $V$. A graph is \emph{split} if
$V=I\cup C$ with $I$ a stable set, $C$ a clique and $I\cap C=\varnothing$. For $J\subseteq I$ and $P\subseteq C$ let
\[
 \begin{aligned}
 N(J)&=\{p\in C:p\text{ is adjacent to some element of }J\},\\
 M(P)&=\{i\in I:i\text{ is not adjacent to some element of }P\}.
 \end{aligned}
\]
We describe a word by its active set $J\cup P$, with $J\subseteq I$ and $P\subseteq C$, and by two sets $J\subseteq U\subseteq I$ and
$P\subseteq U'\subseteq C$. An inactive $i\in I$ is free if $i\in U$ and blocked if not. An inactive $p\in C$ is \emph{blocked} if $p\in U'$ and \emph{free} if not.

\begin{lemma}\label{lem:splitwords}
The words of a split graph are the following, each with multiplicity one, for all $J\subseteq U$ and $P\subseteq U'$:
\[
 \text{type }1:\ U=I,\ U'=N(J);\qquad\qquad \text{type }2:\ U=M(P),\ U'=C.
\]
The extra word is the word of type $2$ with $J=P=\varnothing$.
\end{lemma}
\begin{proof}
The maximal stable subsets of $J\cup P$ are the sets $\{p\}\cup(J\setminus N(p))$ with $p\in P$, where $N(p)$ is the neighbourhood of $p$, and in
some cases $J$. Consider a core on $J\cup P$ with a positive form. Every $p\in P$ lies in a set of the core. By positivity, the best set that contains $p$ is
$\{p\}\cup(J\setminus N(p))$, so all these sets are in the core. If $J$ is also in it, then the weight of $p$ equals the total weight of $J\cap N(p)$,
so $P\subseteq N(J)$. If $J$ is not in it, then $P\ne\varnothing$ and the sets cover $J$, so $J\subseteq M(P)$. Conversely, if
$P\subseteq N(J)$, give each element of $J$ weight $1$ and each $p\in P$ weight $|J\cap N(p)|$. If $P\ne\varnothing$ and $J\subseteq M(P)$, use
the weights $|J\cap N(p)|+1$ instead. The maximizers are the required families.

If $J$ is in the core, every $i\in I\setminus J$ is free, and $p\in C\setminus P$ is free exactly when $J\cup\{p\}$ is stable. This is type 1. If
$J$ is not in the core, every $p\in C\setminus P$ is blocked, and $i\in I\setminus J$ is free exactly when it is nonadjacent to some element of $P$. This is type 2 with
$P\ne\varnothing$. For $P=\varnothing$ we have $M(P)=\varnothing$, and type 2 gives one word with all letters $\sB$.
\end{proof}

\begin{lemma}\label{lem:split}
Let $G$ be a split graph with parts $I,C$ and $V\ne\varnothing$. Then $c(V)=4\cdot2^n$ if $I$ is a maximal stable set and $C$ is a maximal clique,
and $c(V)=3\cdot2^n$ otherwise.
\end{lemma}
\begin{proof}
Consider a word of type 1 with active sets $J,P$ and a word of type 2 with active sets $J',P'$. At an element $i\in I$ outside $J\cup J'$ the letters are $\sF$ and, for the second word, $\sF$ or $\sB$
according to whether $i\in M(P')$. At $p\in C$ outside $P\cup P'$ they are $\sB$ or $\sF$, according to whether $p\in N(J)$, and $\sB$. So
the words are compatible if and only if
\begin{equation}\label{eq:mixed}
 J'=M(P')\setminus J\quad\text{and}\quad P=N(J)\setminus P'.
\end{equation}
Here $J\subseteq I$ and $P'\subseteq C$ are arbitrary, so there are $2^n$ such pairs in each order.

Two words of type 1 are compatible on $I$ if and only if $J'=I\setminus J$. At $p\in C$ each word has the letters $\sA,\sB$ to choose from if $p$ is in $N(J)$,
or $N(J')$ respectively, and has the letter $\sF$ if not. So there are two ways to differ at $p$ if $p\in N(J)\cup N(J')=N(I)$, and none if
$p\notin N(I)$. This gives $2^n$ ordered pairs if $N(I)=C$, that is, if $I$ is a maximal stable set, and none otherwise. In the same way, two words of type 2 give $2^n$ ordered pairs if $M(C)=I$, that is, if $C$ is a maximal clique,
and none otherwise. At least one of the two conditions holds. If $p\in C$ has no neighbour in $I$ and $i\in I$ is adjacent to all of $C$, then $p$ and $i$ are both adjacent
and nonadjacent.
\end{proof}

If $I$ is not a maximal stable set, some $p\in C$ has no neighbour in $I$ and can be moved to $I$. If $C$ is not a maximal clique, some $i\in I$ can be moved to $C$. We
call such a vertex \emph{movable}. So $c(V)=3\cdot2^n$ if and only if there is a movable vertex.

\section{One more vertex}\label{sec:one}
\begin{proposition}\label{prop:one}
If deleting one vertex of $G$ gives a split graph, then $c(V)\ge3\cdot2^n$.
\end{proposition}
\begin{proof}
We may assume that $G$ is not split. Let $G-v$ be split with parts $I,C$, and let $m=|I|+|C|=n-1$. If $c(V\setminus\{v\})=4\cdot2^m$, Corollary~\ref{cor:step} gives
$c(V)\ge6\cdot2^m=3\cdot2^n$. Otherwise there is a movable vertex $s$. We put $s$ into $I$ if it is not adjacent to $v$, and into $C$ if it is. Let
\[
 I'=\{i\in I:i\text{ adjacent to }v\},\qquad C'=\{p\in C:p\text{ not adjacent to }v\},\qquad a=|I'|,\quad b=|C'|.
\]
Both sets are nonempty, since otherwise $v$ could be added to $I$ or to $C$ and $G$ would be split. Either $s\in I\setminus I'$ and $s$ is adjacent to all of $C$, or $s\in C\setminus C'$
and $s$ has no neighbour in $I$.

For $J\subseteq I$ and $P\subseteq C$ let $\alpha=J\cap I'$ and $\beta=P\cap C'$, and let
\[
 \begin{aligned}
 N_0(J)&=(C\setminus C')\cup N(J\setminus I'),&N_1(J)&=N(J)\cap N_0(J),\\
 M_0(P)&=(I\setminus I')\cup M(P\setminus C'),&M_1(P)&=M(P)\cap M_0(P).
 \end{aligned}
\]
Let $R$ be the condition that some $p\in\beta$ is adjacent to every element of $\alpha$. It is false if $\beta=\varnothing$.

\para{Words that are inactive at $v$.} These are the words of Lemma~\ref{lem:splitwords} with a letter at $v$. We call them \emph{old}. In type 1 the sets of the core are $J$ and
$\{p\}\cup(J\setminus N(p))$, $p\in P$. So $v$ is free if and only if $\alpha=\varnothing$ or $R$ holds. In type 2, $v$ is free if and only if $R$ holds.

\para{Words that are active at $v$.} We use the same convention for the sets $U$ and $U'$ as before, for the elements of $I\cup C$. For $J\subseteq U$, $P\subseteq U'$ with the
condition in the table, there are cores on $J\cup P\cup\{v\}$ with the following words.
\[
\begin{array}{c@{\qquad}cc@{\qquad}l@{\qquad}cc}
\toprule
 & U & U' &\text{condition}&\tau&\delta\\
\midrule
 L_1&I&N_1(J)&\alpha\ne\varnothing&2|\alpha|&0\\
 R_1&M_1(P)&C&\beta\ne\varnothing&2|\alpha|+2&4\\
 W_0&M_0(P)&N_0(J)&\text{none}&2|\alpha|+2&2\\
 L_2&I&N(J)&\alpha\ne\varnothing\text{ and }R&1&0\\
 R_2&M(P)&C&\beta\ne\varnothing\text{ and not }R&\tau_*&2\\
\bottomrule
\end{array}
\]
The last two columns are used in the proof, with $\tau_*=\min_{p\in\beta}2|\alpha\setminus N(p)|$. Give $v$ the weight $\tau$, each element of $J$ the weight $2$, and each $p\in P$ the weight
\[
 2|J\cap N(p)|+\delta-\mu_p,\qquad \mu_p=\begin{cases}\max\bigl(0,\ \tau-2|\alpha\setminus N(p)|\bigr)&\text{if }p\in C',\\0&\text{if }p\notin C'.\end{cases}
\]

\emph{The weights are positive.} For $L_1$ and $W_0$ the weight of $p\in P\cap C'$ is $2|(J\setminus I')\cap N(p)|$, which is positive because $p\in N(J\setminus I')$.
For $R_1$ it is $2|(J\setminus I')\cap N(p)|+2$. For $R_2$ it is at least $2$ since nothing is subtracted, and $\tau_*>0$ because $R$ fails. For $L_2$ at most $1$ is subtracted from a positive even number. The
weights of $p\in P\setminus C'$ are clearly positive.

\emph{The maximizers.} Let $p\in P$. The stable sets that contain $p$ but not $v$ have weight at most $2|J|+\delta-\mu_p$, attained by $\{p\}\cup(J\setminus N(p))$. If $p\in C'$,
we may also add $v$ and remove $\alpha\setminus N(p)$, which changes the weight by $\tau-2|\alpha\setminus N(p)|$. So the largest weight of a stable set that contains $p$ is
$2|J|+\delta$ for every $p\in P$. The largest weight without elements of $C$ is $2|J|+\max(0,\tau-2|\alpha|)$, attained by $J$ or by $\{v\}\cup(J\setminus I')$. Comparing these values gives the sets without elements of $C$ that are maximizers:
both $J$ and $\{v\}\cup(J\setminus I')$ for $L_1$, only $J$ for $L_2$, only $\{v\}\cup(J\setminus I')$ for $W_0$, and none for $R_1$ and $R_2$. For every $p\in P$ there is a maximizer that contains $p$.

\emph{Every element is covered.} This is clear for $P$. For $L_1$ and $L_2$ the set $J$ is a maximizer. The vertex $v$ is covered in $L_1$, and also in $L_2$ because of $R$. For $W_0$ the elements of $J\setminus I'$ and $v$
are covered, and $i\in\alpha\subseteq M(P\setminus C')$ lies in a maximizer that contains some $p\in P\setminus C'$ not adjacent to $i$. For $R_1$, every maximizer that contains some $p\in\beta$ contains $v$, because $\tau>2|\alpha\setminus N(p)|$. The elements of $J$ are covered since $J\subseteq M_1(P)$: use some
$p\in P$ for $i\notin I'$, and some $p\in P\setminus C'$ for $i\in I'$. For $R_2$ each $p\in P$ lies in a maximizer without $v$, so $J\subseteq M(P)$ is covered, and
$v$ is in a maximizer because of the choice of $\tau_*$.

\emph{The letters.} An inactive $p\in C$ is free if and only if it can be added to a maximizer without elements of $C$. For $L_1$ this means $p\notin N(J)$, or $p\in C'$ and $p\notin N(J\setminus I')$, that is, $p\notin N_1(J)$. For $L_2$ it means $p\notin N(J)$, for $W_0$ it means
$p\notin N_0(J)$, and for $R_1$ and $R_2$ it never happens. An inactive $i\in I$ is free for $L_1$ and $L_2$ because it can be added to $J$. For $W_0$ it can be added to
$\{v\}\cup(J\setminus I')$ if $i\notin I'$. If $i\in I'$ it needs a maximizer without $v$, which contains some $p\in P\setminus C'$. So the free elements are those of $M_0(P)$. For $R_1$ it needs a maximizer containing some $p\in P$ not adjacent to $i$, with
$p\notin C'$ if $i\in I'$, which gives $M_1(P)$. For $R_2$ it gives $M(P)$. This proves the table. The five families of cores are disjoint. The first three possibilities $L_1,L_2,W_0$ differ in the maximizers without elements of $C$. In $R_1$ no maximizer contains an element of $\beta$ without $v$, and
in $R_2$ there is one.

\para{Counting when $s\in I\setminus I'$.} We count unordered pairs of compatible words. We need $3\cdot2^m$ of them, since $2\cdot3\cdot2^m=3\cdot2^n$. Note that $N(J)=N_0(J)=C$ whenever $s\in J$.
\begin{enumerate}
\item Choose $J\subseteq I$. Take a word $L_1$ if $\alpha\ne\varnothing$ and a word $W_0$ if $\alpha=\varnothing$, and pair it with an old word of type 1 with $J'=I\setminus J$. The letters differ at $v$ and on $I$. In
the case $W_0$ we have $J\subseteq I\setminus I'\subseteq M_0(P)$, as required. One of $J,J'$ contains $s$, so at least one of the two words has $U'=C$. As in the proof of Lemma~\ref{lem:split}
there are two choices at each $p\in C$. This gives $2^m$ pairs.
\item Choose $P\subseteq C$ and $J'\subseteq I$. Take a word $R_1$ if $\beta\ne\varnothing$ and a word $W_0$ if $\beta=\varnothing$, with this $P$ and with $J=U\setminus J'$, and pair it with the old word of type 1 with active sets
$J'$ and $P'=N(J')\setminus P$. The letters differ on $I$. They differ on $C$ if every $p$ outside $P\cup P'$ is in $U'$. This is clear for $R_1$. For $W_0$ we have $P\subseteq C\setminus C'\subseteq N_0(J)$, and $N_0(J)\cup N(J')=C$ because $s$ is in $J$ or in $J'$. This gives $2^m$ pairs.
A pair that was already counted in 1 has the form $W_0$ with $\beta=\varnothing$ and $J'=I\setminus J\supseteq I'$. So at most $2^{m-a-b}$ pairs are counted twice.
\item Choose $J\subseteq I$ with $\alpha\ne\varnothing$ and $P'\subseteq C$. Pair the word $L_1$ with active sets $J$ and $P=N_1(J)\setminus P'$ with the old word of type 2 with active sets $P'$ and $J'=M(P')\setminus J$. This gives $2^m-2^{m-a}$ pairs.
\end{enumerate}
It remains to find $2^{m-a}+2^{m-a-b}$ pairs that were not counted.

First consider an old word of type 1 and an old word of type 2 that satisfy \eqref{eq:mixed}. They are given by $J$ and $P'$, and they are compatible if the letters at $v$ differ. Let $X=J\cap I'$ and $Y=P'\cap C'$. The first word is free at $v$ if and only if
\begin{equation}\label{eq:oldone}
 X=\varnothing\quad\text{or}\quad X\subseteq N(p)\text{ for some }p\in C'\setminus Y,
\end{equation}
since for $X\ne\varnothing$ such a $p$ lies in $N(J)\setminus P'=P$. The second word is free at $v$ if and only if
\begin{equation}\label{eq:oldtwo}
 I'\setminus X\subseteq N(p)\text{ for some }p\in Y,
\end{equation}
since the elements of $I'\setminus M(P')$ are adjacent to all of $P'$. Let $b_*$ be the number of $p\in C'$ that are adjacent to all of $I'$. If $X=\varnothing$ and $Y$ contains none of these
vertices, then \eqref{eq:oldone} holds and \eqref{eq:oldtwo} fails. This gives $2^{m-a-b_*}$ pairs. If $X=I'$ and $Y=C'$, then \eqref{eq:oldone} fails and \eqref{eq:oldtwo} holds. This gives
$2^{m-a-b}$ pairs.

Finally choose $J\supseteq I'$ and $P'\subseteq C$ such that at least one of the $b_*$ vertices is not in $P'$. Pair the word $L_2$ with active sets $J$ and $P=N(J)\setminus P'$ with the old word of type 2 with active sets $P'$ and $J'=M(P')\setminus J$. The
condition $R$ holds, because $\alpha=I'$ and the vertex outside $P'$ is in $P$. This gives $2^{m-a}-2^{m-a-b_*}$ pairs. The total is $3\cdot2^m$.

\para{Counting when $s\in C\setminus C'$.} In the complement of $G$ the set $C$ is stable, $I$ is a clique, $v$ is adjacent to the elements of $C'$ in $C$ and nonadjacent to the elements of $I'$ in $I$, and $s$ is a vertex of $C\setminus C'$ that is adjacent to all of $I$.
So we are in the previous case with $I,I'$ exchanged with $C,C'$. This exchanges $N$ with $M$, $N_0$ with $M_0$ and $N_1$ with $M_1$. If we also exchange $\sF$ with $\sB$, the lists of words $L_1$, $R_1$, $W_0$ and of old words of type 1 and type 2 for the complement become the lists $R_1$, $L_1$, $W_0$, type 2 and type 1 for $G$, apart from the letters
of old words at $v$. In the three counts above one word is active at $v$ and the other is not, so these letters do not matter. Hence the three counts, carried over to $G$, give at least
$3\cdot2^m-2^{m-b}-2^{m-a-b}$ pairs. Each of them involves $L_1$, $R_1$ or $W_0$.

For the remaining pairs we use $G$ itself. Let $\rho$ be the proportion of the subsets $X\subseteq I'$ that are contained in $N(p)$ for some $p\in C'$. Take two old words as in \eqref{eq:mixed}. If $Y=\varnothing$, then \eqref{eq:oldtwo} fails, and
\eqref{eq:oldone} holds for the proportion $\rho$ of the sets $X$. This gives $\rho2^{m-b}$ pairs. If $X=I'$ and $Y=C'$ we get $2^{m-a-b}$ further pairs, as before. Finally choose $P\supseteq C'$ and $J'\subseteq I$ such that $I'\setminus J'$ is not
contained in $N(p)$ for any $p\in C'$. Pair the word $R_2$ with active sets $P$ and $J=M(P)\setminus J'$ with the old word of type 1 with active sets $J'$ and $P'=N(J')\setminus P$. Here $\beta=C'\ne\varnothing$. Every $p\in C'$ is nonadjacent to some
$i\in I'\setminus J'$, and then $i\in M(P)\setminus J'=J$. So $R$ fails, as required. The letters differ on $I$ and on $C$ as in count 2. This gives $(1-\rho)2^{m-b}$ pairs, and the total is at least $3\cdot2^m$.
\end{proof}

\section{All graphs}\label{sec:graphs}
Let $C_4$ and $C_5$ be the cycles on four and five vertices and $2K_2$ the graph formed by two disjoint edges. A graph is split if and only if it has no induced subgraph $2K_2$, $C_4$ or $C_5$ \cite{foldes}. We call a set of four
vertices that induces $2K_2$ or $C_4$ an \emph{obstruction}. A graph is \emph{nearly split} if it is split or becomes split after deletion of one vertex. A graph is \emph{critical} if it has no induced $C_5$, is not nearly split, and
becomes nearly split whenever a vertex is deleted.

\begin{lemma}\label{lem:nine}
A critical graph has at most nine vertices.
\end{lemma}
\begin{proof}
Let $G$ be critical. Its induced subgraphs have no induced $C_5$, so such a subgraph is nearly split if and only if it has no obstruction or some vertex lies in all its obstructions. Hence no vertex lies in all obstructions of $G$. Let $A_1,\dots,A_h$ be a minimal
family of obstructions with empty intersection. The subgraph induced on $A_1\cup\dots\cup A_h$ is not nearly split, so this union is the whole vertex set. By minimality there is, for each $i$, a
vertex $x_i$ that lies in every $A_j$ with $j\ne i$ but not in $A_i$. These vertices are distinct. So $A_i$ contains the $h-1$ vertices $x_j$, $j\ne i$, and $5-h$ further
vertices. Thus $2\le h\le5$, and there are at most $h+h(5-h)=h(6-h)\le9$ vertices.
\end{proof}

By an exhaustive search there are exactly $98$ critical graphs up to isomorphism: $12$ on six vertices, $58$ on seven, $28$ on eight, and none on any other number. For each of them, and for $C_5$, the files that accompany the paper contain multipliers for which the right side of
\eqref{eq:min} is at least $3\cdot2^{|W|}$. Section~\ref{sec:check} gives the details.

\begin{proposition}\label{prop:graph}
Every graph on $n\ge1$ vertices satisfies $c(V)\ge3\cdot2^n$.
\end{proposition}
\begin{proof}
If $G$ is nearly split, use Lemma~\ref{lem:split} or Proposition~\ref{prop:one}. If not, $G$ has an induced $C_5$, or a minimal induced subgraph that is not nearly split, which is then critical. Let $W$ be the vertex
set of this subgraph. There are no large minimal nonfaces, so every pair $i,j\in W$ may be used in Proposition~\ref{prop:local}, and the finite check gives $\sum_Sb(S)\ge3\cdot2^n$.
\end{proof}

\section{A rank inequality}\label{sec:rank}
In this section $Q$ is again any full-dimensional down-closed polytope in $\mathbb R^V_{\ge0}$, with $n\ge1$. Let $\mathcal M$ and $\mathcal M^*$ be the sets of maximal vertices of $Q$ and of $Q^*$.

\begin{lemma}\label{lem:rank}
The number of cores on $V$ satisfies $q(V)\ge1+\rk\bigl(1-x\cdot y\bigr)_{x\in\mathcal M,\,y\in\mathcal M^*}$.
\end{lemma}
\begin{proof}
On $\mathbb R^V\times\mathbb R$ use the nondegenerate pairing $\langle(x,s),(y,s')\rangle=ss'-x\cdot y$. For a core $X$ on $V$ let $L_X$ be the span of the vectors $(x,1)$, $x\in X$, and define $L_{X^*}$ in the same way.

\emph{We have $L_{X^*}=L_X^\perp$.} The inclusion $\subseteq$ is clear. Let $y_0$ be the positive form with maximum $1$ that exposes $X$. Every vertex of $Q$ outside $X$ satisfies $x\cdot y_0<1$, so all points $y$ near $y_0$ with $x\cdot y=1$ for all $x\in X$ belong to $X^*$.
Hence $L_{X^*}$ contains all vectors $(y,1)\in L_X^\perp$. Since $(y_0,1)$ is one of them, they span $L_X^\perp$. In particular $\dim L_X+\dim L_{X^*}=n+1$.

\emph{The cores on $V$ are connected by steps of dimension one.} For $p$ in the open simplex $\{p>0:\sum p_i=1\}$ let $x(p)$ be the point of $Q$ that maximizes $\sum_ip_i\log x_i$. It is unique and
has positive coordinates. Let $y(p)=(p_i/x_i(p))_i$. By optimality $z\cdot y(p)\le1=x(p)\cdot y(p)$ for all $z\in Q$, so $y(p)\in Q^*$. Since $Q^*$ is bounded, the
coordinates of $x(p)$ are bounded away from $0$ when $p$ varies in a compact set, so $x(p)$ is a continuous function of $p$. Let $X(p)$ be the smallest face of $Q$ that contains $x(p)$. It is contained in the face exposed by $y(p)$, so it is exposed by a
small perturbation of $y(p)$, and it is a core on $V$. Every core $X$ on $V$ arises in this way: take a relative interior point $x$ of $X$, a positive form $y$ with maximum $1$ that exposes $X$, and $p_i=x_iy_i$.
Then $x(p)=x$ because the function $\sum_ip_i\log x_i$ is concave with gradient $y$ at $x$. The sets $\{p:x(p)\in X\}$, for the cores $X$ on $V$, are therefore nonempty. They are closed and cover the simplex, which is connected. So any two cores are joined by a sequence in which the sets
of consecutive cores $X,X'$ intersect. If $x(p)\in X\cap X'$, then $X(p)$ is a core contained in both. If $X\subset X'$ are cores, insert a chain of faces between them with dimensions increasing by one. Each face in the chain contains $X$, and it is exposed by a small perturbation of the positive form that exposes $X'$, so
it is a core. This gives a connected graph on the set of cores in which adjacent cores are nested and differ in dimension by one.

\emph{Conclusion.} Order the cores so that each one after the first is adjacent to an earlier one, and add up the spans $L_X$ and $L_{X^*}$ in this order. For the first core the dimensions add up to $n+1$. If the new core contains an earlier adjacent core, the sum of the spans $L_X$ grows by at most one dimension and the sum of the spans $L_{X^*}$ does not grow. If it is contained in an earlier one, the roles are exchanged. At the end
we have, by Lemma~\ref{lem:cover} for $Q$ and $Q^*$, the spans $L$ and $L^*$ of all vectors $(x,1)$ with $x\in\mathcal M$ and $(y,1)$ with $y\in\mathcal M^*$. So $\dim L+\dim L^*\le n+q(V)$. For any core $X$ we have $L^\perp\subseteq L_X^\perp=L_{X^*}\subseteq L^*$. Hence the pairing of $L$ with $L^*$ has rank
$\dim L^*-\dim L^\perp=\dim L+\dim L^*-(n+1)\le q(V)-1$. The matrix $(1-x\cdot y)$ is the matrix of this pairing for two spanning sets.
\end{proof}

We apply the lemma to $Q(\K)$. Its maximal vertices are the $\ind_I$ for the maximal feasible sets $I$. Let $C$ be a maximal clique of the graph of edges. Then $\ind_C\in Q^*$, because a feasible set contains at most one element of $C$. All coordinates of
points of $Q^*$ are at most $1$, so $\ind_C$ is a vertex of $Q^*$. It is maximal: every $v\notin C$ is nonadjacent to some $u\in C$, so $\{u,v\}$ is feasible and $y_u+y_v\le1$ on $Q^*$. Moreover $1-\ind_I\cdot\ind_C=\ind[I\cap C=\varnothing]$. So for every nonempty $S\subseteq V$,
\begin{equation}\label{eq:disjoint}
 q(S)\ge1+\rk\bigl(\ind[I\cap C=\varnothing]\bigr)_{I,C},
\end{equation}
where $I$ runs over any maximal feasible subsets of $S$, and $C$ over any maximal cliques of the graph of edges on $S$.

\section{Large minimal nonfaces: reductions}\label{sec:large}
In this section and the next we assume that $\K$ has a large minimal nonface, and we prove
\begin{equation}\label{eq:average}
 \EE\,b(S)\ge3
\end{equation}
for a uniformly random $S\subseteq V$. By \eqref{eq:extra} this gives $c(V)\ge3\cdot2^n+m(V,\varnothing)$, which is more than we need for \eqref{eq:goal}. By Lemma~\ref{lem:partner} every $S$ has $b(S)\ge2$. We call $b(S)-2$ the \emph{gain} of $S$. We have to show that the expected gain is at least $1$.

\para{One nonface.} Let $R$ be a large minimal nonface and $r=|R|$. The maximal feasible subsets of $R$ are the sets $R\setminus\{i\}$. A family of them covers $R$ if and only if it has at least two members, and every such family is a core on $R$: give the omitted elements $i$ the weight $1$ and the other elements of $R$ the weight $2$.
So $q(R)=2^r-r-1$. On a proper subset $J\subset R$ the only core is $\{J\}$. The elements of $R\setminus J$ are free if $|R\setminus J|\ge2$, and blocked if $|R\setminus J|=1$. For $k\subseteq R$ let $d=|R\setminus k|$. We count the words
with letters $\sA,\sB$ on $k$ and $\sA,\sF$ on $R\setminus k$. There are $2^r-r-1$ with active set $R$, there are $|k|=r-d$ with exactly one inactive element, and $2^d-d-1$ with at least two. The extra word counts if $d=0$. Hence
\begin{equation}\label{eq:large}
 m(R,k)=2^r+2^d-2d-2+\ind[d=0].
\end{equation}
This is $2^r-2$ if $d\in\{1,2\}$, and at least $2^r$ for all other $d$. For a proper subset $t\subset R$ all subsets of $t$ are feasible, and
\begin{equation}\label{eq:proper}
 m(t,k)=2^{|t\setminus k|}+\ind[k=t].
\end{equation}

If $S\cap R=\varnothing$, then $b(S)\ge2^r-2$ by Lemma~\ref{lem:partner} with $t=R$. So the expected gain is at least
\begin{equation}\label{eq:base}
 2^{-r}(2^r-4)=1-4/2^r .
\end{equation}

\para{Several nonfaces.} We first settle three cases.
\begin{enumerate}
\item \emph{There are two large minimal nonfaces, and one of them, $R$, has size $r\ge4$.} Let $R'$ be another one, of size $s$. With probability at least $2^{-s-1}$ the set $S$ is disjoint from $R'$ and contains a given element of $R\setminus R'$. Then the gain is at least $2^s-4$. This adds
at least $(2^s-4)2^{-s-1}=\frac12-2^{1-s}\ge\frac14$ to \eqref{eq:base}, and $4/2^r\le\frac14$.
\item \emph{All large minimal nonfaces have size three, there are at least three of them, and two of them, $R_1$ and $R_2$, have at most one common element.} If $S$ is disjoint from a triple in this list, the gain is at least $4$. So it is enough to show that this happens with probability at least $\frac14$. With probability at least
$\frac18+\frac18-\frac1{32}$ the set $S$ is disjoint from $R_1$ or $R_2$. For a third triple $R_3$, with probability at least $\frac1{32}$ the set $S$ is disjoint from $R_3$ but contains a given element of $R_1\setminus R_3$ and a given element of $R_2\setminus R_3$.
\item \emph{There are exactly two large minimal nonfaces, both have size three, and they have at most one common element.} Let $W=R_1\cup R_2$. Every edge inside $W$ joins $R_1\setminus R_2$ to $R_2\setminus R_1$, since two elements of the same triple form a feasible set. So there are $2^9=512$ possible systems $\K[W]$ if $R_1\cap R_2=\varnothing$ and
$2^4=16$ if $|R_1\cap R_2|=1$. For all of them we have checked that $m(W,k)\ge12$ for every $k\subseteq W$ (Section~\ref{sec:check}). So the gain is at least $10$ if $S\cap W=\varnothing$, and at least $4$ if $S$ is disjoint from exactly one of the triples. The expected gain is at least $4\cdot\frac{14}{64}+\frac{10}{64}=\frac{66}{64}$ in the first case and
$4\cdot\frac6{32}+\frac{10}{32}=\frac{34}{32}$ in the second.
\end{enumerate}
Two cases remain. Either there is only one large minimal nonface $R$, of size $r\ge3$, or there are at least two, all of size three, and any two of them have exactly two common elements. In the second case let $R$ be any one of them.

\para{Private neighbours.} For $i\in R$ let
\[
 D_i=\bigl\{v\in V\setminus R:\ \{i,v\}\text{ is an edge and }(R\setminus\{i\})\cup\{v\}\in\K\bigr\}.
\]
A vertex $v\in D_i$ is adjacent to $i$ and to no other element of $R$. So the sets $D_i$ are disjoint. Moreover $v$ lies in no large minimal nonface. This is clear if $R$ is the only one. Otherwise such a nonface would be $\{v\}\cup T$ with $T\subset R$ and $|T|=2$. It
cannot contain the edge $\{i,v\}$, so $T=R\setminus\{i\}$, and $\{v\}\cup T$ is feasible by the definition of $D_i$.

\begin{lemma}\label{lem:cliques}
If every $D_i$, $i\in R$, is nonempty and some $D_i$ is not a clique, then \eqref{eq:average} holds.
\end{lemma}
\begin{proof}
We use Proposition~\ref{prop:local} for small sets $W$. Pairs with at least one element outside $R$ in the sets $W$ below may be used, because the elements of the $D_i$ lie in no large minimal nonface. We do not use pairs inside $R$. The multipliers are described in Section~\ref{sec:check}.

\emph{Size $r=3$.} Let $R=\{1,2,3\}$ and suppose first that there are $x_i\in D_i$ that do not form a clique. Let $W=R\cup\{x_1,x_2,x_3\}$. The minimal nonfaces in $W$ are $R$, the edges $\{i,x_i\}$, and at most two edges among
$x_1,x_2,x_3$. Up to relabelling there are three cases, with $0$, $1$ and $2$ such edges. The right side of \eqref{eq:min} is $224$, $220$ and $212$ in these cases. All are at least $3\cdot64=192$, which proves \eqref{eq:average}. Otherwise all edges between different sets $D_i$ are present, and some $D_i$ contains two nonadjacent elements $x,y$. Take $z\in D_j$ with $j\ne i$ and
$W=R\cup\{x,y,z\}$. Here the right side of \eqref{eq:min} is $200$.

\emph{Size $r\ge4$.} Then $R$ is the only large minimal nonface. Suppose first that $x\in D_i$ and $y\in D_j$ are nonadjacent, with $i\ne j$. Let $W=\{i,j,x,y\}$. The graph on $W$ consists of the two disjoint edges $ix$ and $jy$. Without using the pair $ij$ we get the value $38$ for the right side of \eqref{eq:min}. So for each fixed
$S\setminus W$ the average gain over the $16$ sets $S\cap W$ is at least $\frac{38}{16}-2=\frac38$. We use this if $S$ contains an element of $R\setminus\{i,j\}$, which has probability at least $\frac34$. These sets are not disjoint from $R$, so we may add $\frac34\cdot\frac38>\frac14$ to \eqref{eq:base}, which
suffices. Otherwise all edges between different sets $D_i$ are present and some $D_i$ contains two nonadjacent elements $x,y$. Take $z\in D_j$ with $j\ne i$ and $W=\{i,x,y,z\}$. The graph on $W$ is a four-cycle, and $i$ is the only element of $R$ in $W$. The right side of \eqref{eq:min} is again $38$. We use this if $S$ contains an
element of $R\setminus\{i\}$, and conclude as before.
\end{proof}

\section{Large minimal nonfaces: the main case}\label{sec:balance}
Let $R$ be the nonface chosen in the last section. By Lemma~\ref{lem:cliques} we may assume that some $D_i$ is empty or that all $D_i$ are cliques. Choose three elements of $R$, among them one with $D_i=\varnothing$ if there is one. We call them $1,2,3$. For $B\subseteq V\setminus R$ let $J(B)=1$ if at least two of the sets $D_1,D_2,D_3$ are contained in $B$, and
$J(B)=0$ otherwise. We write $S=B\cup U$ with $U=S\cap R$. The next two lemmas compare the gains for $U\ne R$ with the gain for $U=R$.

\begin{lemma}\label{lem:inactive}
For every $B\subseteq V\setminus R$,
\begin{equation}\label{eq:inactive}
 \sum_{U\subsetneq R}\bigl(b(B\cup U)-2\bigr)\ \ge\ 2^r-2-2J(B).
\end{equation}
\end{lemma}
\begin{proof}
All terms are nonnegative. By \eqref{eq:large}, every core on $B$ has at least $2^r-2$ compatible words. So the term $U=\varnothing$ is at least $2^r-4$, which suffices if $J(B)=1$. It is at least $2(2^r-2)-2\ge2^r-2$ if $q(B)\ge2$. So let $J(B)=0$ and $q(B)=1$, let $w$ be the word of the only core on $B$, and let $d$ be the number of
blocked elements of $w$ in $R$. If $d\notin\{1,2\}$, the term $U=\varnothing$ is at least $2^r-2$.

\emph{The case $d=2$.} The term $U=\varnothing$ is at least $2^r-4$, so we need a further gain of $2$. Let $i\in R$ be free for $w$. We show that $U=\{i\}$ has gain at least $2$. This holds if $q(B\cup\{i\})\ge2$. So let $X'$ be the only core on $B\cup\{i\}$, exposed by the positive form $\ell'$. By Lemma~\ref{lem:cover} the family $X'$ contains all
maximal feasible subsets of $B\cup\{i\}$. Let $\ell$ be the positive form that exposes the only core $X$ on $B$, extended by $\ell_i=0$. The feasible subsets of $B\cup\{i\}$ that maximize $\ell$ are the sets $I$ with $I\setminus\{i\}\in X$. They cover $B\cup\{i\}$, since $i$ is free for $X$. Each of them can be enlarged to a maximal feasible subset of $B\cup\{i\}$ without
decreasing $\ell$. So the family $X''$ of the sets in $X'$ that maximize $\ell$ also covers $B\cup\{i\}$. It is exposed by $\ell+\varepsilon\ell'$ for small $\varepsilon>0$, so it is a core on $B\cup\{i\}$, and $X''=X'$. Now if $j\in R\setminus\{i\}$ is free for $X'$, then $I\cup\{j\}\in\K$ for some $I\in X'$, and $I\setminus\{i\}\in X$ shows that $j$ is free for $X$. Hence the two elements of $R$ that
are blocked for $X$ are also blocked for $X'$. By Lemma~\ref{lem:partner} and \eqref{eq:proper} with $t=R\setminus\{i\}$ the word of $X'$ has at least $2^2$ compatible words.

\emph{The case $d=1$.} We show that $w$ has at least $2^r$ compatible words. Let $j$ be the element of $R$ that is blocked for $w$. Since $J(B)=0$, at least two of $D_1,D_2,D_3$ are not contained in $B$. So there are $i\in R\setminus\{j\}$ and $v\in D_i\setminus B$. We use Lemma~\ref{lem:partner} with $t=R\cup\{v\}$. The minimal nonfaces in $t$ are $R$ and $\{i,v\}$. We count words of $Q[t]$
with letters $\sA,\sB$ on $R\setminus\{j\}$ and $\sA,\sF$ at $j$. The letter at $v$ must lie in one of the sets $\{\sA,\sB\}$ and $\{\sA,\sF\}$, depending on $w$.

First let $v$ be inactive. On $R$ we have the $2^r-2$ words from \eqref{eq:large}. They belong to the cores on $R$ and to the cores $\{R\setminus\{l\}\}$ with $l\in R\setminus\{j\}$. The element $v$ is free exactly when the core contains the set $R\setminus\{i\}$. This holds for $2^{r-1}-1$ cores on $R$ and for one of the others. So $v$ is free for $2^{r-1}$ of these words and blocked for the other $2^{r-1}-2$. In
either case at least $2^{r-1}-2$ words have the right letter at $v$.

Now let $v$ be active. The maximal feasible subsets of $R\cup\{v\}$ are $(R\setminus\{i\})\cup\{v\}$ and $R\setminus\{l\}$, $l\ne i$. For every nonempty $E\subseteq R\setminus\{i\}$ the family of $(R\setminus\{i\})\cup\{v\}$ and the sets $R\setminus\{l\}$, $l\in E$, is a core on $R\cup\{v\}$: give weight $1$ to $v$ and to the elements of $E$, and
weight $2$ to $i$ and to the other elements of $R$. This gives $2^{r-1}-1$ words. There are three more, with active sets $(R\setminus\{i\})\cup\{v\}$, $(R\setminus\{j\})\cup\{v\}$ and $(R\setminus\{i,j\})\cup\{v\}$. In the first and the third the active set is feasible and is the only member of the core. In the second take equal weights, so that the core consists of
$R\setminus\{j\}$ and $(R\setminus\{i,j\})\cup\{v\}$. When $i$ is inactive, it is blocked by $v$. When $j$ is inactive, it is free, because $(R\setminus\{i\})\cup\{v\}$ is feasible. So the three words have the right letters. In total there are at least $(2^{r-1}-2)+(2^{r-1}-1)+3=2^r$ words.
\end{proof}

\begin{lemma}\label{lem:active}
For a uniformly random $B\subseteq V\setminus R$,
\begin{equation}\label{eq:active}
 \EE\bigl[b(B\cup R)-2\bigr]\ \ge\ 2+2\,\EE J(B).
\end{equation}
\end{lemma}
\begin{proof}
Let $S=B\cup R$. Call $i\in\{1,2,3\}$ \emph{good} for $B$ if there is a maximal feasible subset $I_i$ of $S$ that contains $R\setminus\{i\}$ and no element adjacent to $i$. Then $i\notin I_i$, because $R$ is infeasible. For a good $i$ let $C_i$ be a maximal clique of the graph on $S$ that contains $i$. Then $I_i\cap C_i=\varnothing$, and for another good $j$ we have $i\in I_j\cap C_i$. So the matrix in \eqref{eq:disjoint} for these
sets is an identity matrix, and $q(S)-1$ is at least the number of good elements.

If $D_i\cap B=\varnothing$, then $i$ is good: extend $R\setminus\{i\}$ to a maximal feasible subset $I_i$ of $S$. An element of $I_i$ adjacent to $i$ would lie outside $R$ and would belong to $D_i\cap B$.

\emph{Some $D_i$ is empty.} We may assume $D_1=\varnothing$. Then $1$ is always good, and for $i=2,3$ the element $i$ is good with probability at least $p_i=2^{-|D_i|}$. Since $b(S)-2\ge2(q(S)-1)$, the expected gain is at least $2(1+p_2+p_3)$. Moreover $J(B)=1$ only if $D_2\subseteq B$ or $D_3\subseteq B$, so $\EE J(B)\le p_2+p_3$.

\emph{All $D_i$ are cliques.} Fix $B_0=B\setminus(D_1\cup D_2\cup D_3)$. For $i=1,2,3$ let $I_i$ be a maximal feasible subset of $B_0\cup R$ that contains $R\setminus\{i\}$. As before it contains no element adjacent to $i$. Let
\[
 E_i=\{v\in D_i:I_i\cup\{v\}\in\K\},\qquad p_i=2^{-|E_i|},\qquad \mathcal A_i=\{B\cap E_i=\varnothing\}.
\]
Given $B_0$, the events $\mathcal A_1,\mathcal A_2,\mathcal A_3$ are independent and have probabilities $p_1,p_2,p_3$. If $\mathcal A_i$ occurs, then $I_i$ is still a maximal feasible subset of $S$: an element of $B\cap D_j$ with $j\ne i$ is adjacent to $j\in I_i$, and an element of $B\cap D_i$ cannot be added to $I_i$ because it is not in $E_i$. So $i$ is good. By Lemma~\ref{lem:cover}
some core on $S$ contains $I_i$. All elements of $E_i$ are free for this core. Since $E_i$ is a clique, every nonempty subset of $E_i$ carries a core whose other letters on $E_i$ are $\sB$, and there is also the extra word. So $m(E_i,E_i)\ge2^{|E_i|}=1/p_i$, and the core has at least $1/p_i$ compatible words. Every other core has at least two. Therefore
\[
 b(S)-2\ \ge\ 2\sum_{i=1}^3\ind_{\mathcal A_i}+\max_i\,\ind_{\mathcal A_i}\Bigl(\frac1{p_i}-2\Bigr)_+ ,
\]
where $(x)_+=\max(x,0)$. Order the indices so that $p_1\le p_2\le p_3$. The maximum is at least its term for the first $i$ such that $\mathcal A_i$ occurs. So, given $B_0$, the expected gain is at least
\begin{equation}\label{eq:three}
 2(p_1+p_2+p_3)+\sum_{i=1}^3(1-2p_i)_+\prod_{j<i}(1-p_j).
\end{equation}
If $J(B)=1$, then at least two of the sets $E_1,E_2,E_3$ are contained in $B$. This has conditional probability
\[
 P=p_1p_2+p_1p_3+p_2p_3-2p_1p_2p_3 .
\]
We show that \eqref{eq:three} is at least $2+2P$. The $p_i$ are powers of $\frac12$. If $p_2=1$, then $p_3=1$ and $P=1$, and the first part of \eqref{eq:three} is at least $4$. If $p_2\le\frac12$, we replace $(1-2p_i)_+$ by $1-2p_i$. Then \eqref{eq:three} minus $2+2P$ is at least
\[
 1-2p_1-p_2+p_1p_2+2p_1p_2p_3 .
\]
This does not increase if we replace $p_3$ by $p_2$. The result, $1-2p_1-p_2+p_1p_2+2p_1p_2^2$, is decreasing in $p_1$, so it is at least its value at $p_1=p_2$, which is $(1-2p_2)(1-p_2-p_2^2)\ge0$. Averaging over $B_0$ gives \eqref{eq:active}.
\end{proof}

Take the expectation of \eqref{eq:inactive} over $B$ and add \eqref{eq:active}. The sum of the gains over all $U\subseteq R$ has expectation at least $2^r$. Dividing by $2^r$ gives \eqref{eq:average}. Together with Proposition~\ref{prop:graph} this proves \eqref{eq:goal}, and with it the inequality in Theorem~\ref{thm:main}, for every independence system.

\section{Equality and excess}\label{sec:gap}
By Proposition~\ref{prop:sum} and \eqref{eq:goal},
\begin{equation}\label{eq:excess}
 N(\K)-3^{n+1}=\sum_{U\ne\varnothing}\bigl(c(U)-3\cdot2^{|U|}\bigr),
\end{equation}
and every term is nonnegative. We compute the terms that appear in Theorem~\ref{thm:gap}.

\emph{A minimal nonface $R$ of size $r\ge3$.} By Section~\ref{sec:large} the active sets of real words on $R$ are all subsets, with $2^r-r-1$ cores on $R$ and one core on every other subset. The core on $\varnothing$ has $m(R,R)=2^r$ compatible words, by \eqref{eq:large} with $d=0$. If the active set $J$ satisfies $1\le|J|\le r-1$, a compatible word is inactive on $J$, and by
\eqref{eq:proper} there are exactly two. A core on $R$ also has exactly two. The extra word has $m(R,\varnothing)=2^{r+1}-2r-2$, by \eqref{eq:large} with $d=r$. Hence
\[
 c(R)=2^r+2(2^r-2)+2(2^r-r-1)+2^{r+1}-2r-2=3\cdot2^r+4(2^r-r-2).
\]
For $r=2$ the last term is $0$.

\emph{A path on four vertices.} This is a split graph whose clique consists of the two middle vertices. Both parts are maximal, so $c=4\cdot16$ by Lemma~\ref{lem:split}, and the term is $16$.

\emph{Two disjoint edges.} The words of one edge are $\sF\sF$, $\sA\sB$, $\sB\sA$, $\sA\sA$ and the extra word. Among the four real words there are $3+2+2+1=8$ compatible ordered pairs. The polytope $Q$ of two disjoint edges is a product, its cores are the products of cores, and its real words are the pairs of real words. So there are $64$ compatible pairs of real words. The extra word is compatible with
the $2\cdot2$ words made from $\sF\sF$ and $\sA\sA$. So $c=64+8=72$, and the term is $72-48=24$.

\emph{A four-cycle.} The polytope $Q$ of two disjoint edges $12$ and $34$ is given by $x\ge0$, $x_1+x_2\le1$, $x_3+x_4\le1$. Its antiblocker is generated, as a down-closed polytope, by the points $(1,1,0,0)$ and $(0,0,1,1)$, so it is $Q$ for the four-cycle with nonadjacent pairs $12$ and $34$. By Lemma~\ref{lem:dual} the two graphs have the same number $c=72$.

The sets $U$ in these four cases are different, so \eqref{eq:gap} follows from \eqref{eq:excess}.

\para{Equality in Theorem~\ref{thm:main}.} If $N(\K)=3^{n+1}$, there is no large minimal nonface, so $\K$ consists of the stable sets of a graph. By \eqref{eq:gap} it has no induced path on four vertices, no induced four-cycle and no induced pair of disjoint edges. These are exactly the threshold graphs \cite{chvatal}. Conversely let $G$ be a threshold graph and $U\ne\varnothing$. Then $G[U]$ is threshold. Build it up vertex by
vertex, and put each vertex into $C$ if it is adjacent to all earlier ones and into $I$ otherwise. This is a split partition, and the first vertex may be put into either part. So it is movable, and $c(U)=3\cdot2^{|U|}$ by Lemma~\ref{lem:split}. Hence $N(G)=3^{n+1}$. This completes the proof of Theorem~\ref{thm:main}.

\para{Excess at most $16$.} Let $n\ge4$ and $0<N(\K)-3^{n+1}\le16$. Suppose that $\K$ has a large minimal nonface $R$. If $|R|\ge4$, the term of $R$ is at least $40$. If $|R|=3$, the term of $R$ is $12$. Take $v\in V\setminus R$ and $U=R\cup\{v\}$. By \eqref{eq:average} and \eqref{eq:extra} for $\K[U]$, and Lemma~\ref{lem:roof},
\[
 c(U)-3\cdot2^4\ \ge\ m(U,\varnothing)\ \ge\ m(R,\varnothing)=8 .
\]
So the excess is at least $20$, a contradiction. Hence $\K$ comes from a graph $G$, which is not threshold. By \eqref{eq:gap} the excess is $16$, and $G$ has exactly one induced path on four vertices and no induced four-cycle or pair of disjoint edges.

Let the path be $1,2,3,4$ in this order and let $z$ be another vertex. We show that $z$ is adjacent to $2$ and $3$ and not to $1$ or $4$. If $z$ is adjacent to none or to all of the path, then the graph on $\{1,2,3,4,z\}$ is split, with $z$ in $I$ or in $C$, and both parts are maximal. By Lemma~\ref{lem:split} its term is $4\cdot32-3\cdot32=32$, which is too much. If $z$ has one neighbour on the path, then $z$ and three consecutive vertices of the path, beginning with this neighbour, form a second induced path. The complement of the path is
again a path on four vertices, so the same holds if $z$ has three neighbours. If the neighbours are $1,2$, then $1z$ and $34$ are two disjoint edges. If they are $1,3$, then $1,2,3,z$ is a four-cycle. If they are $1,4$, then $z,1,2,3$ is another induced path. The pairs $3,4$ and $2,4$ are symmetric. Only the pair $2,3$ remains. The other vertices of $G$ induce a graph without the three forbidden subgraphs, so it is threshold.

Conversely, let $G$ consist of the path $1,2,3,4$ and a threshold graph on a set $T$, joined as in the theorem. Let $U$ be nonempty. Suppose first that $U$ contains the path and some elements of $T$. Take a split partition of $G[U\cap T]$ with a movable vertex and add $2,3$ to $C$ and $1,4$ to $I$. This is a split partition of $G[U]$ with the same movable vertex, so $c(U)=3\cdot2^{|U|}$. For $U=\{1,2,3,4\}$ the term is $16$. Finally suppose that $U$ does not contain the whole path.
We claim that $G[U]$ is threshold. It is split, so it is enough to show that $G$ has no induced path on four vertices other than $1,2,3,4$. Such a path has a vertex in $T$ and is not contained in $T$. The vertices of $T$ in it have the same neighbours outside $T$. In a path on four vertices no set of two or three vertices has this property. So the path has one
vertex $t$ in $T$. Together with $1,2,3$ or $2,3,4$ it contains a triangle, and together with $1,2,4$ or $1,3,4$ it has an isolated vertex. This is a contradiction. So $N(G)-3^{n+1}=16$, and Theorem~\ref{thm:gap} is proved.\qed

\section{The finite checks}\label{sec:check}
The programs and data are at \url{https://github.com/macklpgr/twisted-prisms}. All arithmetic is exact. The proof depends on three finite statements.
\begin{enumerate}
\item[(a)] There are $12$, $58$ and $28$ critical graphs on six, seven and eight vertices, and no others. For these $98$ graphs and for $C_5$ the listed multipliers make the right side of \eqref{eq:min} at least $3\cdot2^{|W|}$.
\item[(b)] In the six cases of Lemma~\ref{lem:cliques} the listed multipliers give the stated values of \eqref{eq:min}.
\item[(c)] For the $512+16$ systems on two triples in Section~\ref{sec:large} we have $m(W,k)\ge12$ for all $k\subseteq W$.
\end{enumerate}

\para{Lower bounds for $m(t,k)$.} It is enough to list some of the cores, since \eqref{eq:cost} allows any lower bound $m_0\le m$. Let $p\subseteq W$. Take a set of linear forms on $\mathbb R^p$ with coefficients $0$ and $1$ such that every element of $p$ has coefficient $1$ in one of them. Take the maximal feasible subsets of $p$ at which all these forms attain their maximum. If this family is nonempty and covers $p$, it is a core,
because the sum of the forms is positive and exposes it. The program lists all cores that arise in this way, each once, for all $p\subseteq W$. It finds the free elements by adding single elements to the sets of the core, and it adds the extra word. A word with active set $p\subseteq t$ and free set $f$ is counted in $m_0(t,k)$ if and only if $k\cap f=\varnothing$ and $t\setminus k\subseteq p\cup f$. For (c) the
coefficients $0,1,2$ are used.

\para{Completeness of the list.} By the proof of Lemma~\ref{lem:nine} the vertex set of a critical graph is a union of $h$ obstructions $A_1,\dots,A_h$ with $2\le h\le5$, where $A_i$ consists of the vertices $x_j$ with $j\ne i$ and $5-h$ further vertices. For at most eight vertices the program runs through all such configurations, all ways to put $2K_2$ or $C_4$ on the sets $A_i$, and all choices of the
remaining pairs. It keeps the critical graphs and compares them with the list. For nine vertices we have $h=3$, and the three pairs of further vertices are disjoint. If a further vertex of $A_1$ is deleted, then $A_2$ and $A_3$ remain. They meet only in $x_1$, so all remaining obstructions contain $x_1$. The program first chooses the graph on the seven vertices of $A_2\cup A_3$, then the neighbours of each of the two further vertices
of $A_1$, subject to this condition, and then combines the choices.

\para{Results.} A multiplier is a tuple $(t,i,j,w)$ as in Proposition~\ref{prop:local}. For (a) there are $17045$ positive multipliers. The denominator $D$ is $1$ for all graphs except one, where it is $2$. The least value of the right side of \eqref{eq:min} minus $3\cdot2^{|W|}$ is as follows.
\begin{center}
\begin{tabular}{lcccc}
\toprule
Graphs&$C_5$&six vertices&seven vertices&eight vertices\\
\midrule
Number&1&12&58&28\\
Least surplus&10&0&16&32\\
\bottomrule
\end{tabular}
\end{center}
For (b), with $D=1$, number the elements from $0$. The two cases for $r\ge4$ have the edges $02,13$ (where the pair $01$ is not used) and $02,03,12,13$. The four cases for $r=3$ have the nonface $012$, whose pairs are not used, and the edges
\[
 03,14,25;\qquad 03,14,25,34;\qquad 03,14,25,34,35;\qquad 03,04,15,35,45 .
\]
The values are $38,38,224,220,212,200$.

The multipliers were found by linear programming in floating point and then rounded. The proof uses only the integer check. The checks were done by two programs that were written separately and share no code. The second one finds the critical graphs by extending all graphs without induced $C_5$ one vertex at a time, and it uses a larger supply of forms. We also compared the list of critical
graphs with the one obtained directly from the definition by filtering the lists of all graphs on up to nine vertices from the program \texttt{geng} \cite{nauty}.

\para{A test of the theorems.} A third program counts the faces of $H(\K)$ from its vertices, without using any part of the proof. It finds the facets by the double description method and then all intersections of facets. We ran it for all independence systems on at most six elements ($1$, $2$, $5$, $20$, $180$ and $16143$ systems up to isomorphism for $n=1,\dots,6$) and for the $1044$ graphs on seven vertices. The
expansion \eqref{eq:sum}, the inequalities \eqref{eq:goal} and \eqref{eq:gap}, and both descriptions of equality hold in all these cases.

\section{Remarks}\label{sec:remarks}
\para{Split graphs.} Let $G$ be a split graph with parts $I$ and $C$. On $\mathbb R\times\mathbb R^V$, with coordinate $x_0$ on the first factor, let
\[
 y_0=x_0-\sum_{p\in C}x_p,\qquad y_p=x_p\ \ (p\in C),\qquad y_i=2x_i-x_0+\sum_{p\in C\cap N(i)}x_p\ \ (i\in I).
\]
This is an invertible linear change of coordinates. For $J\subseteq I$ the vertex $(1,\ind_J)$ has $y_0=1$, $y_p=0$ for all $p$, and $y_i=1$ or $-1$ according to whether $i\in J$. A vertex $(1,\ind_{J\cup\{p\}})$ with $p\in C$ has $y_p=1$. Its other coordinates in $\{0\}\cup C$ are $0$, and $y_i=0$ if $i$ is adjacent to $p$ and $y_i=\pm1$ if not. All choices of signs occur. So the set of vertices of $H(G)$ is invariant
under changing the sign of any $y$-coordinate. Hence the bound $N(G)\ge3^{n+1}$ for split graphs is also a case of the theorem for polytopes with this symmetry \cite{cp,sw}.

\para{Two disjoint edges.} A polytope $P\subset\mathbb R^d$ is \emph{locally anti-blocking} \cite{sw} if the orthogonal projection to each coordinate subspace maps $P$ into itself. We show that $H(G)$ does not have this property in any linear coordinates if $G$ consists of the edges $12$ and $34$. Otherwise there would be a basis of vectors $u$ of $\mathbb R^5$, each with a linear form $h$ such that $h(u)=1$ and
$v-h(v)u\in H(G)$ for all $v\in H(G)$. We show that $x_0(u)=0$ for each such $u$, so there is no such basis. Suppose $x_0(u)>0$, replacing $(u,h)$ by $(-u,-h)$ if necessary. The nine vertices with $x_0=1$ are $v_{a,a'}=(1,\ind_a+\ind_{a'})$ with $a\in\{\varnothing,1,2\}$ and $a'\in\{\varnothing,3,4\}$. Since $|x_0|\le1$ on $H(G)$, we have $h(v_{a,a'})\ge0$. For a clique $C$ the form $f_C=2\sum_{i\in C}x_i-x_0$ takes only the values $\pm1$ on
vertices, so $|f_C|\le1$ on $H(G)$. If $f_C(u)>0$, then $h(v)\le0$ for the vertices $v$ with $f_C(v)=-1$. If $f_C(u)<0$, then $h(v)\le0$ for those with $f_C(v)=1$. The numbers $f_C(u)$ for $C=\{1\},\{2\},\{1,2\}$ are not all zero, because $x_0(u)\ne0$. So there is an $a$ such that $h(v_{a,a'})=0$ for all $a'$. This gives $h(e_3)=h(e_4)=0$, where $e_i$ are the
unit vectors. In the same way $h(e_1)=h(e_2)=0$. Then also $h(e_0)=0$, so $h=0$, a contradiction.

\para{A question.} Proposition~\ref{prop:sum} and Sections~\ref{sec:dual} and~\ref{sec:rank} hold for every full-dimensional down-closed polytope $Q$, with integral vertices or not. Is $c(V)\ge3\cdot2^n$ for all of them? This would prove Kalai's bound for the twisted prisms over all such polytopes. Our proof uses that $Q$ has $0/1$ vertices in \eqref{eq:monotone} and in Sections~\ref{sec:split}--\ref{sec:graphs}, \ref{sec:large} and~\ref{sec:balance}.

\section*{Contributions and use of AI}
The mathematics in this paper was found and written by AI systems run by Mack Grenfell. GPT-6.3 Astra, working in Codex, found the theorems and proofs, the multipliers and the second checking program. Claude Opus 5.6 merged two earlier drafts, checked and rewrote the proofs, added the last sum in \eqref{eq:gap}, the case of large nonfaces in the second part of Theorem~\ref{thm:gap} and the first two remarks in Section~\ref{sec:remarks}, and wrote the first checking
program and the program that counts faces. The finite checks in Section~\ref{sec:check} are done by programs. Nothing in the paper has been verified in a proof assistant. No person has checked the proofs, and the paper has not been peer reviewed.


\begin{thebibliography}{99}\small
\bibitem{cp} G.~R. Chambers and E.~Portnoy, \emph{A note on Kalai's $3^d$ conjecture}, preprint, 2022. \arx{2211.09215}.
\bibitem{chvatal} V.~Chv\'atal and P.~L. Hammer, \emph{Aggregation of inequalities in integer programming}, Annals of Discrete Mathematics \textbf{1} (1977), 145--162. \dto{10.1016/S0167-5060(08)70731-3}.
\bibitem{dl} J.~A. De Loera, E.~Fang, S.~Guo, J.~Lu, S.~Morales, Y.~Yao and H.~Zheng, \emph{A short certified proof of Kalai's $3^d$ conjecture in dimension five}, preprint, 2026. \arx{2612.32282}.
\bibitem{foldes} S.~F\"oldes and P.~L. Hammer, \emph{Split graphs}, Proceedings of the Eighth Southeastern Conference on Combinatorics, Graph Theory and Computing, Congressus Numerantium \textbf{19} (1977), 311--315.
\bibitem{fhsz} R.~Freij, M.~Henze, M.~W. Schmitt and G.~M. Ziegler, \emph{Face numbers of centrally symmetric polytopes produced from split graphs}, Electronic Journal of Combinatorics \textbf{20} (2013), no.~2, P32. \dto{10.37236/3315}.
\bibitem{fulkerson} D.~R. Fulkerson, \emph{Blocking and anti-blocking pairs of polyhedra}, Mathematical Programming \textbf{1} (1971), 168--194. \dto{10.1007/BF01584085}.
\bibitem{hansen} A.~B. Hansen, \emph{On a certain class of polytopes associated with independence systems}, Mathematica Scandinavica \textbf{41} (1977), 225--241. \dto{10.7146/math.scand.a-11716}.
\bibitem{kalai} G.~Kalai, \emph{The number of faces of centrally-symmetric polytopes}, Graphs and Combinatorics \textbf{5} (1989), 389--391. \dto{10.1007/BF01788696}.
\bibitem{nauty} B.~D. McKay and A.~Piperno, \emph{Practical graph isomorphism, II}, Journal of Symbolic Computation \textbf{60} (2014), 94--112. \dto{10.1016/j.jsc.2013.09.003}.
\bibitem{sw} R.~Sanyal and M.~Winter, \emph{Kalai's $3^d$ conjecture for unconditional and locally anti-blocking polytopes}, Proceedings of the American Mathematical Society \textbf{153} (2025), 279--290. \arx{2308.02909}.
\bibitem{swz} R.~Sanyal, A.~Werner and G.~M. Ziegler, \emph{On Kalai's conjectures concerning centrally symmetric polytopes}, Discrete and Computational Geometry \textbf{41} (2009), 183--198. \dto{10.1007/s00454-008-9104-8}.
\bibitem{stanley} R.~P. Stanley, \emph{On the number of faces of centrally-symmetric simplicial polytopes}, Graphs and Combinatorics \textbf{3} (1987), 55--66. \dto{10.1007/BF01788529}.
\end{thebibliography}
\end{document}